\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.2cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Positive spectral divergence of convex Wigner cutoffs in high dimension},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Wigner distribution, Weyl cutoff, Flandrin conjecture, random signs, convex body}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Convex Wigner cutoffs]{Positive spectral divergence of convex Wigner cutoffs in high dimension}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf1}

\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\left\|#1\right\|}
\begin{document}
\begin{abstract}
We answer the higher-dimensional convex Wigner-integral question of Bennett, Guti\'errez, Nakamura and Oliveira in the negative for every \(d\ge4\), giving concentric near-ball convex cutoffs with positive Weyl spectral edge at least \(c_d R^{d-7/2}\), the rate predicted heuristically by Trapasso. Disjoint full-dimensional negative-fringe caps and an exact single-sign deletion identity yield the lower bound for an actual normalized quadratic form, also on real-analytic convex bodies with strictly positive curvature.
\end{abstract}
\maketitle

\section{Introduction}
For \(f,g\in\mathcal S(\R^d)\) we use the Wigner distribution
\[
 W(f,g)(x,\xi)=\int_{\R^d} e^{-2\pi i y\cdot\xi}
 f(x+y/2)\overline{g(x-y/2)}\,dy.
\]
It is Hermitian, so \(W(g,f)=\overline{W(f,g)}\), and \(W(f,f)\) is real. For bounded measurable \(E\subset\R^{2d}\) the Weyl cutoff \(A_E=\operatorname{Op}^w(\one_E)\) is Hilbert--Schmidt by the square-integrable-symbol identity, and self-adjoint because the symbol is real. With inner products linear in the first entry,
\[
 \langle A_E f,g\rangle=I_E(f,g):=\int_E W(f,g),\qquad
 \sup\operatorname{spec} A_E=\sup_{\norm{f}_2=1} I_E(f,f).
\]
One may restrict the supremum to Schwartz functions by density. These are signed quadratic integrals, not integrals of the absolute value.

Flandrin's proposed constant-one bound in the phase plane fails already for a square, by Delourme, Duyckaerts and Lerner \cite{DDL}. The weaker question asks for a uniform bound independent of the convex set. Bennett, Guti\'errez, Nakamura and Oliveira \cite[(10.1), Theorem 10.1 and Question 11.4]{BGNO} discuss this question and the higher-dimensional setting, proving a planar bound with an arbitrarily small area loss. Trapasso \cite[Theorem 1.1]{T} recently proved the uniform two-sided bound in the phase plane and, in his Section 5 (pp.\ 21--22 and Figure 4), described a high-dimensional coherent-state interference mechanism predicting the gain \(R^{d-7/2}\). That part of \cite{T} is explicitly a heuristic, with a rigorous study deferred. We prove the predicted divergence, retaining the signed upper spectral edge.

\begin{theorem}\label{thm:main}
For every integer \(d\geq4\) there exist \(c_d>0\) and \(R_d\geq1\) such that for every real \(R\geq R_d\), there are a compact convex body \(E_R\subset\R^{2d}\) and \(f_R\in\mathcal S(\R^d)\), \(\norm{f_R}_2=1\), satisfying
\begin{equation}\label{eq:main}
 B(0,R-10^{-4}R^{-3})\subset E_R\subset B(0,R),\qquad
 I_{E_R}(f_R,f_R)\geq c_d R^{d-7/2}.
\end{equation}
The same lower bound, with altered \(c_d\), holds for convex bodies of real-analytic boundary and strictly positive principal curvatures, with inner radius \(R-2\cdot10^{-4}R^{-3}\).
\end{theorem}
In particular, for \(d\geq4\) both the uniform positive spectral bound and a bound \(C_{d,\delta}|E|^\delta\) for every \(\delta>0\) fail; the latter fails whenever \(\delta<(2d-7)/(4d)\).

Our argument makes rigorous the geometric exponent in \cite{T}, rather than introducing a different heuristic. It directly evaluates the cap volume in the full phase dimension and handles every interference term in the quadratic expansion of the chosen wavefunction, without assuming that the satellites have negligible pairwise interference.

\section{Gaussian packets and signed interference}

Let \(z=(x,\xi)\in\R^{2d}\) and \(J(x,\xi)=(-\xi,x)\), so \(J\) is orthogonal and \(z\cdot Jz=0\). Define
\[
 g(t)=2^{d/4}e^{-\pi|t|^2},\qquad
 g_w(t)=e^{2\pi i b\cdot(t-a/2)}g(t-a),\quad w=(a,b).
\]
Both have norm one. We claim that
\begin{align}
 W(g,g_w)(z)&=2^d e^{-2\pi |z-w/2|^2}e^{2\pi i Jw\cdot z},\label{eq:cross}\\
 W(g_w,g_w)(z)&=2^d e^{-2\pi|z-w|^2}\geq0.\label{eq:diag}
\end{align}
To verify \eqref{eq:cross}, substitute \(s=y+a\) into the defining integral. The sum of the Gaussian exponents becomes \(2|x-a/2|^2+|s|^2/2\), and the oscillation becomes
\[
 e^{2\pi i(a\cdot\xi-b\cdot x)}
 e^{-2\pi i s\cdot(\xi-b/2)} .
\]
Taking the Fourier transform of \(e^{-\pi|s|^2/2}\) gives
\(2^{d/2}e^{-2\pi|\xi-b/2|^2}\), which together with the product of the normalization factors \(2^{d/2}\) proves \eqref{eq:cross}. For the diagonal identity, the two modulation factors in the Wigner integral have product $e^{2\pi i b\cdot y}$, since their arguments differ by $y$. The two Gaussian exponents sum to $2|x-a|^2+|y|^2/2$. Thus direct integration gives
\[
 W(g_w,g_w)(x,\xi)=2^{d/2}e^{-2\pi|x-a|^2}
  \int_{\R^d}e^{-\pi|y|^2/2}e^{-2\pi i y\cdot(\xi-b)}dy
 =2^d e^{-2\pi(|x-a|^2+|\xi-b|^2)},
\]
which is \eqref{eq:diag}. Thus the Wigner density of each individual packet is nonnegative everywhere; its interference with \(g\) has a Gaussian envelope of constant peak amplitude around the midpoint \(w/2\).

\section{Full-dimensional negative-fringe caps}\label{sec:geom}
Put \(m=2d\), \(k=m-1\), \(\varepsilon=10^{-4}\) and \(h=\varepsilon R^{-3}\) for \(R\geq1\). Write \(B_R\) for the closed ball of radius \(R\) in \(\R^m\). For \(y\in\partial B_R\), let
\[
 C_y=\{z\in B_R:(y/R)\cdot z>R-h\}.
\]
If \(z\in C_y\), then
\begin{equation}\label{eq:capdist}
 |z-y|^2=|z|^2+R^2-2y\cdot z<2Rh=2\varepsilon R^{-2}.
\end{equation}
The cap is a genuinely \(m\)-dimensional set. With \(\omega_k\) the volume of the \(k\)-dimensional unit ball, its volume equals the integral of the spherical cross-sections:
\begin{align}
 |C_y|
 &=\omega_k\int_0^h(2Rt-t^2)^{k/2}\,dt\notag\\
 &\geq (h/2)\omega_k(Rh/2)^{k/2}
 =c_m R^{-k-3} .\label{eq:capvol}
\end{align}
The inequality uses $h/2\le t\le h\le R$, so $2Rt-t^2\ge Rt\ge Rh/2$. In terms of the actual parameters,
\[
 \frac h2\omega_k(Rh/2)^{k/2}
 =\omega_k 2^{-1-k/2}\varepsilon^{1+k/2} R^{-3-k},
\]
which verifies the exponent and that the constant is positive in every fixed dimension.

\subsection{Global packet midpoints}
Fix a unit vector \(u_0\) and an orthonormal coordinate frame in its tangent space \(u_0^\perp\). Let \(b=1/(10\sqrt k)\). On the cube \([-bR,bR]^k\) take all points \(v_j\) of the lattice \(4\Z^k\). Set
\[
 m_j=\sqrt{R^2-|v_j|^2}\,u_0+v_j\in\partial B_R,\qquad
 w_j=2m_j .
\]
Here \(|v_j|\leq R/10\). The orthogonal projection onto \(u_0^\perp\) recovers \(v_j\), so \(|m_j-m_\ell|\geq4\) for \(j\ne\ell\). There are
\begin{equation}\label{eq:M}
 c_m R^k\leq M\leq C_m R^k
\end{equation}
such points for sufficiently large \(R\): each coordinate interval has \(2\lfloor bR/4\rfloor+1\) points, comparable to \(R\). This separation is used for the caps only; no linear independence or estimate on the Gram matrix of the associated \(g_{w_j}\) is required.

\subsection{Local fringe caps}
For each \(j\) write \(u_j=m_j/R\). Complete \(e_1=Ju_j\) to an orthonormal tangent frame \(e_1,\ldots,e_k\) in \(u_j^\perp\). Consider the chart on \([-b,b]^k\)
\[
 y_j(v)=\sqrt{R^2-|v|^2}\,u_j+\sum_{a=1}^k v_a e_a .
\]
Since \(|v|\leq1/10\), rationalizing the square-root difference gives
\begin{equation}\label{eq:chart}
 |y_j(v)-m_j|\leq |v|+\frac{|v|^2}{R+\sqrt{R^2-|v|^2}}
 \leq 11/100 .
\end{equation}
The phase of the central-satellite interference on this chart is exactly
\(Jw_j\cdot y_j(v)=2R v_1\). Select the grid
\begin{equation}\label{eq:grid}
 v_1=(\ell_1+\tfrac12)/(2R),\qquad
 v_a=\ell_a/(2R)\quad(2\leq a\leq k),\qquad
 \ell_a\in\Z,\ |v_a|\leq b .
\end{equation}
At every selected point the phase is \(\ell_1+1/2\), so the real interference achieves the negative cosine maximum there. The shifted lattices have spacing \(1/(2R)\); each coordinate yields at least \(4bR-1\geq 2bR\) points for sufficiently large \(R\). Thus each chart has at least \(c_mR^k\) selected centers, and distinct centers are separated by at least \(1/(2R)\), again by orthogonal projection.

For \(z\in C_{y_j(v)}\) centered at one of these points, \eqref{eq:capdist} gives
\[
 |Jw_j\cdot z-Jw_j\cdot y_j(v)|
 \leq 2R |z-y_j(v)|<2\sqrt{2\varepsilon}<1/6 .
\]
The cosine of \(2\pi Jw_j\cdot z\) is therefore at most \(-1/2\). By \eqref{eq:chart} and \eqref{eq:capdist}, \(|z-m_j|<1\). Substitution into \eqref{eq:cross} yields
\begin{equation}\label{eq:neg}
 \operatorname{Re} W(g,g_{w_j})(z)
 \leq -2^{d-1}e^{-2\pi}=:-a_d<0 .
\end{equation}
The caps in a given chart are pairwise disjoint since the diameter of their containing balls is \(2\sqrt{2\varepsilon}/R<1/(2R)\), smaller than the center separation. For distinct charts each cap is contained in the unit ball about \(m_j\) and these balls are disjoint because their centers are separated by at least four.

Let \(D_j\) be the union of the selected caps in chart \(j\). The \(D_j\) are pairwise disjoint, with each a union of at least \(c_mR^k\) disjoint caps of volume at least \(c_mR^{-k-3}\). By \eqref{eq:capvol} and \eqref{eq:neg},
\begin{equation}\label{eq:dent}
 |D_j|\gtrsim_m R^{-3},\qquad
 -\operatorname{Re} I_{D_j}(g,g_{w_j})
 \geq a_d |D_j|\gtrsim_d R^{-3}.
\end{equation}
This is the full-dimensional dent mass: every individual cap has tangential diameter of order at most \(R^{-1}\) in all directions. The many caps per chart recover the loss \(R^{-3}\) at each satellite.

\section{Random-sign selection of a positive quadratic form}

Let \(\sigma=(\sigma_1,\ldots,\sigma_M)\) range uniformly over \(\{\pm1\}^M\). With independent signs define
\[
 f_\sigma=g+M^{-1/2}\sum_{j=1}^M\sigma_j g_{w_j},
 \qquad
 E_\sigma=B_R\cap
 \bigcap_{j:\sigma_j=1}\bigcap_{v\ \mathrm{in\ grid}\ j}
              \{z:(y_j(v)/R)\cdot z\leq R-h\}.
\]
Each \(E_\sigma\) is compact and convex, and contains \(B_{R-h}\), since the supporting normals in these cuts are unit vectors. The disjointness proved above gives the exact identity
\begin{equation}\label{eq:indicator}
 \one_{E_\sigma}=\one_{B_R}-\sum_j\one_{\{\sigma_j=1\}}\one_{D_j}.
\end{equation}
It matters that each deleted region depends on its own single sign, rather than a product of several signs.

Expanding the actual signed numerator gives
\begin{align}
 I_{E_\sigma}(f_\sigma,f_\sigma)
 &= I_{E_\sigma}(g,g)+M^{-1}\sum_j I_{E_\sigma}(g_{w_j},g_{w_j})\notag\\
 &\quad+2M^{-1/2}\sum_j\sigma_j
    \operatorname{Re}I_{E_\sigma}(g,g_{w_j})\notag\\
 &\quad+2M^{-1}\sum_{j<\ell}\sigma_j\sigma_\ell
     \operatorname{Re}I_{E_\sigma}(g_{w_j},g_{w_\ell}).\label{eq:expand}
\end{align}
The first two groups are nonnegative for every sign choice by \eqref{eq:diag}. For \(j\ne\ell\), \(\E[\sigma_j\sigma_\ell]=0\). Moreover
\(\E[\sigma_j\sigma_\ell\one_{\{\sigma_i=1\}}]=0\) for every \(i\), because at least one of the distinct signs \(j,\ell\) is independent of the indicator and has mean zero. The precise computation is
\[
\begin{aligned}
 \E\big[\sigma_j\sigma_\ell I_{E_\sigma}(g_{w_j},g_{w_\ell})\big]
 &=I_{B_R}(g_{w_j},g_{w_\ell})\E[\sigma_j\sigma_\ell]\\
 &\quad-\sum_i I_{D_i}(g_{w_j},g_{w_\ell})
       \E[\sigma_j\sigma_\ell\mathbf1_{\{\sigma_i=1\}}]=0 .
\end{aligned}
\]
For $i=j$ the independent sign $\sigma_\ell$ has mean zero; for $i=\ell$ so does $\sigma_j$; for all other $i$ both signs are independent of the indicator. The identity holds for the complex pairing and hence for its real part. Thus every satellite--satellite term in expectation is exactly zero, irrespective of size or sign.

Similarly, \(\E[\sigma_j]=0\), \(\E[\sigma_j\one_{\{\sigma_i=1\}}]=0\) if \(i\ne j\), and \(\E[\sigma_j\one_{\{\sigma_j=1\}}]=1/2\). Therefore
\[
 \E[\sigma_j\operatorname{Re}I_{E_\sigma}(g,g_{w_j})]
 =-\tfrac12\operatorname{Re}I_{D_j}(g,g_{w_j})
 \gtrsim_d R^{-3}.
\]
Combining with \eqref{eq:expand}, \eqref{eq:dent} and \eqref{eq:M} gives
\begin{equation}\label{eq:num}
 \E[I_{E_\sigma}(f_\sigma,f_\sigma)]
 \gtrsim_d M^{1/2}R^{-3}\gtrsim_d R^{d-7/2}.
\end{equation}
On the other hand the full Hilbert norm expansion is
\[
 \|f_\sigma\|_2^2=\|g\|_2^2+M^{-1}\sum_j\|g_{w_j}\|_2^2
 +2M^{-1/2}\sum_j\sigma_j\Re\langle g,g_{w_j}\rangle
 +2M^{-1}\sum_{j<\ell}\sigma_j\sigma_\ell\Re\langle g_{w_j},g_{w_\ell}\rangle .
\]
The cross terms have zero expectation by the centered independent signs, so
\[
 \E[\norm{f_\sigma}_2^2]=\norm{g}_2^2+M^{-1}\sum_j\norm{g_{w_j}}_2^2=2.
\]
If a sign choice has $f_\sigma=0$, its numerator is zero. Let $Z_\sigma=\|f_\sigma\|_2^2$ and $Y_\sigma=I_{E_\sigma}(f_\sigma,f_\sigma)$. Since $\E Z_\sigma=2>0$, there is a nonzero choice. For $Z_\sigma>0$ set $q_\sigma=Y_\sigma/Z_\sigma$. Then exactly
\[
 \frac{\E Y_\sigma}{\E Z_\sigma}
 =\sum_{\sigma:Z_\sigma>0}
 \frac{2^{-M}Z_\sigma}{\E Z_\sigma}\,q_\sigma,
 \qquad\sum_{\sigma:Z_\sigma>0}\frac{2^{-M}Z_\sigma}{\E Z_\sigma}=1 .
\]
This is a weighted average of the actual real Rayleigh quotients, without any pointwise upper bound on the Gaussian Gram matrix. Thus at least one sign choice satisfies
\[
 \frac{I_{E_\sigma}(f_\sigma,f_\sigma)}{\norm{f_\sigma}_2^2}
 \geq \frac{\E[I_{E_\sigma}(f_\sigma,f_\sigma)]}
            {\E[\norm{f_\sigma}_2^2]}
 \gtrsim_d R^{d-7/2}.
\]
Normalize this \(f_\sigma\) to obtain \(f_R\), and take \(E_R=E_\sigma\). This gives \eqref{eq:main}, with a lower bound for the actual signed upper spectral edge. In particular no replacement by a cross-Wigner norm, or absolute value of the final signed quadratic numerator, has occurred.

The same sign computation also explains its applicability beyond the particular Gaussian construction: for any Hermitian local integral form with a fixed normalized base and normalized satellite states of pointwise nonnegative diagonal density, let the distinct deletion regions be disjoint and each depend on the associated sign alone. If \(b_j=-\operatorname{Re}I_{D_j}(g,g_j)\geq0\), use satellite coefficients \(c_j=b_j/(\sum_i b_i^2)^{1/2}\) when the denominator is positive. The expected numerator is at least \(\sum_j c_j b_j=(\sum_j b_j^2)^{1/2}\), while the expected squared norm is two. The same weighted averaging then produces a quotient at least \(\tfrac12(\sum_j b_j^2)^{1/2}\), provided the resulting deletion sets are admissible. This observation relies on the exact indicator and positivity hypotheses; it does not control a general signed union with overlapping deletion regions.

\section{Smooth analytic approximation and the volume consequence}

For fixed \(R\) and a successful sign choice, write the resulting body as the intersection of \(N\) inequalities
\[
 g_0(z)=|z|^2-R^2\leq0,\qquad
 g_i(z)=u_i\cdot z-(R-h)\leq0,\quad 1\leq i<N,
\]
where the \(u_i\) are unit cut normals. For \(\lambda>0\) define the real-analytic function
\[
 \Phi_\lambda(z)=\lambda^{-1}\log\!\left(\sum_{i=0}^{N-1}e^{\lambda g_i(z)}\right),
 \qquad E_\lambda=\{\Phi_\lambda\leq0\}.
\]
The log-sum bounds \(\max_i g_i\leq\Phi_\lambda\leq\max_i g_i+\lambda^{-1}\log N\) show \(E_\lambda\subset E_R\), and every strictly interior point of \(E_R\) eventually belongs to \(E_\lambda\). On \(B_{R-2h}\) all \(g_i\), \(i\geq1\), are \(\leq-h\); also \(g_0\leq -4Rh+4h^2\leq-h\). Hence for \(\lambda^{-1}\log N\leq h/2\), \(B_{R-2h}\) lies in the interior of \(E_\lambda\).

To check curvature, put \(p_i=e^{\lambda g_i}/\sum_j e^{\lambda g_j}\), so \(p_0>0\). Direct differentiation gives
\[
 \nabla^2\Phi_\lambda
 =\sum_i p_i\nabla^2g_i
  +\lambda\left(\sum_i p_i\nabla g_i\otimes\nabla g_i
   -\Big(\sum_i p_i\nabla g_i\Big)\otimes
          \Big(\sum_i p_i\nabla g_i\Big)\right).
\]
For each real vector $v$ the quadratic form of the covariance matrix in the second summand equals
\[
 \sum_i p_i (v\cdot\nabla g_i)^2
       -\left(\sum_i p_i(v\cdot\nabla g_i)\right)^2
 =\sum_i p_i\left(v\cdot\nabla g_i-\sum_jp_j(v\cdot\nabla g_j)\right)^2\ge0.
\]
Also $\nabla^2g_i=0$ for every $i\ge1$, while $\nabla^2g_0=2I$. Thus the first summand is $2p_0I$ with $p_0>0$. Thus \(\nabla^2\Phi_\lambda>0\) everywhere. No point on the zero level has vanishing gradient because a zero gradient of a differentiable convex function is a global minimum, whereas \(\Phi_\lambda(0)<0\). The implicit-function theorem yields a real-analytic boundary, and its second fundamental form with outward normal \(\nabla\Phi_\lambda/|\nabla\Phi_\lambda|\) is the restriction of \(\nabla^2\Phi_\lambda/|\nabla\Phi_\lambda|\) to the tangent space, which is positive definite. Hence the boundary has strictly positive principal curvatures.

The boundary of \(E_R\) is null (it is contained in a sphere and finitely many planes). Therefore \(\one_{E_\lambda}\to\one_{E_R}\) almost everywhere as \(\lambda\to\infty\). For fixed \(f_R\), dominated convergence, using integrability of its Schwartz Wigner density, proves \(I_{E_\lambda}(f_R,f_R)\to I_{E_R}(f_R,f_R)\). Choose \(\lambda\) sufficiently large to retain at least half the already obtained positive lower bound. This proves the analytic-boundary assertion.

All of these bodies have volume comparable to \(R^{2d}\), by the concentric inclusions, so the lower bound is also \(c_d |E|^{(2d-7)/(4d)}\). This grows by a positive power for \(d\geq4\), and excludes any uniform positive spectral bound or small-loss bound with exponent \(\delta<(2d-7)/(4d)\). The cases \(d=2,3\) and the optimal higher-dimensional volume growth remain undecided here. The planar uniform theorem is already \cite[Theorem 1.1]{T}; we do not address its sharp constant.

\section*{Reproducibility}
The accompanying \texttt{anc/replay.py} in the source archive checks cap-grid bounds, disjointness inequalities, half-integer phase centers, and single-sign cancellation for finite instances. Run \texttt{python3 anc/replay.py} from the extracted source directory. The analytic volume, Gaussian and curvature estimates, and the general signed selection, are proved directly above.

\paragraph{Lean formalization.} The paper-specific directory is \href{https://github.com/alizeisnotalice/Lean-Formalizations/tree/ea6b0cd6089ef444866945ed41199c188524dce1/positive-spectral-divergence-of-convex-wigner-cutoffs-in-high-dimension}{Lean-Formalizations}.

\section*{Use of generative AI and author responsibility}
OpenAI ChatGPT assisted with mathematical research, computation, and preparation of this manuscript. The authors take full responsibility for the content of this paper.

\end{document}